\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.90in,bottom=.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\definecolor{link}{HTML}{005F9B}
\usepackage[colorlinks=true,allcolors=link,pdfauthor={twinheterodox},
pdftitle={Algebraic coefficients of mock modular forms of nonpositive integral weight}]{hyperref}
\usepackage{bookmark}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\dr}{\mathrm{dR}}

\newcommand{\trdeg}{\operatorname{trdeg}}

\newcommand{\ess}{\mathcal S}

\newcommand{\FF}{\mathcal F}

\newcommand{\Qq}{\overline{\mathbb Q}_2}

\newcommand{\Arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\newcommand{\head}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\title{\LARGE\bfseries Algebraic coefficients of mock modular forms\\[2pt] of nonpositive integral weight}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 13, 2026}

\begin{document}
\maketitle
\begin{abstract}
For a scalar mock modular form of nonpositive integral weight with cuspidal shadow, we prove that all positive-index coefficients are algebraic exactly when the polar coefficients at every cusp are algebraic and every newform in the shadow has complex multiplication (CM). With algebraic polar coefficients, we prove that the field generated by the positive-index coefficients has transcendence degree equal to the number of non-CM Dirichlet twist classes in the shadow. We also prove that in each arithmetic progression of positive indices, transcendental coefficients are absent or have positive lower relative density. We use OpenAI's period orbit theorem. When the positive-index coefficients are algebraic and the shadow is nonzero, we deduce exponential growth of their common denominators from a theorem of Wang, Yi and Zhang.
\end{abstract}

\section{What the shadow determines}

Write \(\Delta=\sum_{n\ge1}\tau(n)q^n=q-24q^2+\cdots\) for Ramanujan's cusp form, with \(q=e^{2\pi iz}\).
For an associated mock modular form of weight \(-10\), Guerzhoy, Kent and Ono \cite[Theorem~1.1]{GKO} showed that its coefficients satisfy
\[
                n^{11}a_n=b_n+\tau(n)a_1,\qquad b_n\in\Q,\quad n\ge1.
\]
We prove that \(a_1\) is transcendental even over \(\K(\pi)\). Thus \(a_n\) is algebraic exactly when \(\tau(n)=0\). Whether such an index exists is Lehmer's problem. We also show that \(a_1\) and two critical values of \(L(\Delta,s)\) recover the entire period matrix of \(\Delta\) over \(\K(\pi)\) (Section~\ref{sec:delta}).

The mock modular form is the holomorphic part of a harmonic Maass form \(F\). Differentiation and conjugation of its nonholomorphic part give a cusp form, the \emph{shadow}, with the normalization below. Here \(F\) is a \emph{good lift} of \(\Delta\). Its shadow is \(\Delta/\|\Delta\|^2\) for the Petersson norm, and its principal part at infinity, including the constant, is rational. For other newforms one uses their coefficient field and allows no poles at other cusps.

Ono asked whether the first positive coefficient of a good lift is algebraic exactly when the newform has complex multiplication (CM) \cite[Problem~1]{Ono}. Guerzhoy, Kent and Ono asked the corresponding question for the whole series, allowing real characters \cite[p.~3]{GKO}. Bruinier, Ono and Rhoades proved the CM direction \cite{BOR}. Ehlen, Li and Schwagenscheidt \cite{ELS} constructed such lifts over the newform's coefficient field.

Their Conjecture~1.5 allows general shadows. Could different non-CM contributions cancel throughout the series? We prove that they cannot. The polar terms matter too. Adding a transcendental multiple of a weakly holomorphic form can change the coefficients while preserving the shadow.

Suppose the polar terms are algebraic and exactly two distinct non-CM newforms occur, alongside any CM contributions. If the two are Dirichlet twists, one transcendental number suffices for all positive coefficients. Otherwise some pair of coefficients is algebraically independent. The period orbit theorem \cite[Theorem~7.3]{OAI} lets us vary one period ratio per twist class independently.

\subsection{The results}
Throughout, \(k=r+2\) with \(r\) a nonnegative integer. Let \(F\) be a scalar harmonic weak Maass form of weight \(2-k=-r\) on a congruence subgroup. We use the ordinary integral weight action, passing to a principal congruence subgroup to remove any character trivial there. At each cusp, after slashing by a matrix in \(\SL_2(\Z)\), we require a finite polynomial in nonpositive Fourier powers followed by an exponentially decreasing remainder. In particular the shadow
\[
             g=\xi_{-r}F=2iy^{-r}\overline{\partial_{\bar z}F},
             \qquad z=x+iy,
\]
is a cusp form of weight \(k\). We allow \(g=0\). At infinity choose a positive integral period \(w\) and write the holomorphic part as
\(F^+=\sum_{n\gg-\infty} a_n \exp(2\pi i nz/w)\).
Positive coefficients will mean those with index \(n>0\). The \emph{polar terms} mean just the strictly negative powers in such expansions. The constant is separate.

Pass to a principal level \(M\ge5\) divisible by \(w\) and replace \(F(z)\) by \(F(Mz)\). This puts us on \(\Gamma_1(N)\) with \(N=M^2\), as explained in Section~\ref{sec:jet}. With \(q=\exp(2\pi iz)\) we can now use period one. We reuse the notation \(a_n\) and \(g\) in these coordinates. Decompose the transformed shadow into the oldform basis
\[
                 f(dz),\qquad Ld\mid N,
\]
where \(f\) runs through normalized primitive cusp forms of weight \(k\) and level \(L\), including all characters. Call a constituent active if its coefficient is nonzero. For counting we group primitive forms \(f,f'\) together when some Dirichlet character \(\chi\) satisfies
\(a_p(f')=\chi(p)a_p(f)\) at all but finitely many primes. We count the actual complex eigenforms. Galois conjugacy alone does not identify two of them. Write \(s(g)\) for the number of active non-CM classes under this equivalence.

\begin{theorem}\label{th:classification}
All \(a_n\) for \(n>0\) are algebraic if and only if both conditions hold.
\begin{enumerate}
\item All polar terms of \(F\) at all cusps have algebraic coefficients.
\item Every active primitive form in the shadow has CM.
\end{enumerate}
For algebraicity of the entire holomorphic part these conditions suffice when \(r>0\). When \(r=0\) one must also require \(a_0\) algebraic at the specified cusp.
\end{theorem}

\begin{theorem}\label{th:rank}
Let \(E\) be the field generated over \(\K\) by the polar coefficients at all cusps. There are period ratios \(t_1,\ldots,t_{s(g)}\) algebraically independent over \(\K(\pi)\) such that
\[
                \K(a_n:n>0)=E(t_1,\ldots,t_{s(g)}).
\]
There are linearly independent cusp forms \(B_1,\ldots,B_{s(g)}\) over \(E\) such that in the period-one coordinates
\begin{equation}\label{eq:series}
 n^{k-1}a_n=b_n+\sum_{j=1}^{s(g)}t_j\,a_n(B_j),\qquad b_n\in E,\quad n>0.
\end{equation}
Each \(B_j\) is supported in the oldform basis on exactly the coefficientwise conjugates of the active terms of one non-CM class. If \(E=\K\), then
\[
 \trdeg_{\K}\K(a_n:n>0)
 =\trdeg_{\K(\pi)}\K(\pi,a_n:n>0)=s(g)
\]
and \(a_n\) is algebraic precisely when every \(a_n(B_j)\) vanishes.
\end{theorem}

Changing to a larger common \(M\) replaces the new shadow by a nonzero scalar times a dilation. It preserves the primitive labels and multiplies their dilation indices by the same integer. A common multiple compares any two choices. The field of the coefficients is unchanged by inserting zeros.

\begin{corollary}\label{co:ono}
Suppose the polar terms are algebraic and the shadow is a nonzero multiple of a normalized newform \(f\), at its native level with period one. If \(f\) has CM, every positive coefficient is algebraic. Otherwise
\[
                 a_n\text{ is transcendental}
                     \quad\Longleftrightarrow\quad a_n(f)\ne0 .
\]
In the latter case all positive coefficients lie in \(\K+\K a_1\), and \(a_1\) is transcendental even over \(\K(\pi)\).
\end{corollary}
\begin{proof}
After dilation there is a single basis element in the shadow. Undo the dilation in \eqref{eq:series} and use \(a_1(f)=1\). Conjugation of coefficients preserves their zeros.
\end{proof}

For the good lifts of \cite{Ono,GKO}, the conditions on the principal parts include the required constant at infinity in weight zero. Corollary~\ref{co:ono} therefore answers the questions above. For complex nebentypus the conjugation in Theorem~\ref{th:rank} matters even though it disappears from this zero test.

\begin{theorem}\label{th:density}
In each residue class modulo any positive integer, either every positive coefficient is algebraic or the transcendental coefficients have positive lower relative density. This holds without a condition on the poles. With algebraic polar terms the relative density exists.
\end{theorem}

\begin{theorem}\label{th:den}
If the positive coefficients are algebraic and \(g\ne0\), the least positive integer \(A_X\) making \(A_Xa_n\) algebraic integers for \(1\le n\le X\) satisfies \(\log A_X=\Theta(X)\).
\end{theorem}

\begin{corollary}\label{co:residue}
Assume the polar terms are algebraic. Fix a residue \(a\bmod m\). Write \(g_{-a,m}\) for the sum of the Fourier terms of the shadow with index \(-a\bmod m\), using the same period as for \(F\).
\begin{enumerate}
\item If \(g_{-a,m}=0\), the positive coefficients in \(a\bmod m\) are algebraic with bounded common denominator.
\item If \(g_{-a,m}\ne0\) has only CM constituents, these coefficients are algebraic and the logarithm of their common denominator through \(X\) is \(\Theta(X)\).
\item If \(g_{-a,m}\) has a non-CM constituent, the transcendental coefficients in \(a\bmod m\) have positive relative density.
\end{enumerate}
\end{corollary}

\head{The opposite residue}
At period one, the projection onto \(a\bmod m\) averages the translates \(F(z+j/m)\) with multipliers \(\exp(-2\pi i aj/m)\). Applying \(\xi_{-r}\) conjugates the multipliers, selecting \(-a\bmod m\) in the shadow.

For example, keep only indices \(1\bmod3\) in the good lift of \(\Delta\). Its shadow keeps indices \(2\bmod3\). Up to the Petersson normalization, this shadow is half the difference between \(\Delta\) with the multiples of \(3\) removed and its quadratic twist modulo \(3\). The first coefficient of the lift remains transcendental. By Theorem~\ref{th:density} a positive proportion of the coefficients in \(1\bmod3\) are transcendental, although all coefficients in the other two classes now vanish.

\head{The conjecture}
A CM newform is a theta series of an imaginary quadratic Hecke character. Ehlen, Li and Schwagenscheidt express it in binary theta series \cite[Proposition~2.6]{ELS}. A positive rational dilation scales the quadratic form and preserves this description. Thus Theorems~\ref{th:classification} and \ref{th:den} give both assertions of \cite[Conjecture~1.5]{ELS} in the scalar nonpositive integral weights considered here. Weight one and strictly half-integral weights are outside the argument.

\head{External inputs}
For the non-CM direction we use the full period orbit theorem \cite[Theorem~7.3]{OAI}. Its proof is an external input. The general statement is outside the accompanying Lean Comparator statements. Theorem~\ref{th:den} uses \cite[Theorem~1.1]{WYZ} and is independent of that orbit theorem. The verification note at the end records the scope of the independent review.

\section{How the shadow enters the proof}\label{sec:jet}

Our first task is to differentiate away the nonholomorphic terms without losing the shadow. Put \(D=(2\pi i)^{-1}\partial_z\). The differentiated form
\[
                       h=D^{r+1}F
\]
remembers the shadow through a cohomology class. The class fixes the transcendental part of the coefficients.

\subsection{Choosing the level and the polar terms}
For \(A=\operatorname{diag}(M,1)\), one has \(A\Gamma_1(M^2)A^{-1}\subset\Gamma(M)\).
Indeed conjugation multiplies the upper right entry by \(M\) and divides the lower left by \(M\). Direct differentiation gives the new shadow \(M^{r+1}g(Mz)\).
Passing to a smaller subgroup repeats cusp data, possibly changing local coordinates. For a rational matrix of positive determinant carrying one cusp to another, use integral cusp matrices at both ends. The matrix between them is upper triangular and acts by \(z\mapsto az+b\) with \(a>0\) rational and \(b\) rational. The slash factor is algebraic and the Fourier phases are roots of unity. Thus changes of level, these dilations and their inverses preserve algebraicity of the polar data. We work at period one until specified otherwise.

At a cusp of period \(w\), each nonholomorphic term is a multiple of
\[
        \Gamma(r+1,4\pi my/w)\exp(-2\pi imz/w),\qquad m>0.
\] The incomplete gamma function reduces these to polynomials of degree at most \(r\) in \(y\) times antiholomorphic exponentials. This follows also by integrating the equation for \(\partial_{\bar z}F\). No \(y^{r+1}\) term occurs because the shadow is cuspidal. Bol's identity, applied at each cusp as in \cite[Theorem~1.1]{BOR}, gives
\begin{equation}\label{eq:der}
       h\vert_k\sigma=D^{r+1}(F\vert_{-r}\sigma)^+
        =\sum_{n\ne0}(n/w_\sigma)^{r+1}a_{\sigma,n}
                           \exp(2\pi i nz/w_\sigma).
\end{equation}
Here \(w_\sigma\) is the period used at that cusp. In particular \(h\) is weakly holomorphic and has zero constant term at every cusp. Denote this last space by \(\ess_k^!\).

\begin{lemma}\label{lem:linear}
Let \(K\subseteq\C\) be a field containing \(\K\) and let \(h\in\ess_k^!\). If all positive coefficients at infinity of \(h\) belong to \(K\), then all its cusp expansions are over \(K\). If just its polar terms at all cusps are over \(K\), some \(h_0\in\ess_k^!\) defined over \(K\) has those same polar terms. Then \(h-h_0\) is a cusp form.
\end{lemma}
\begin{proof}
Bound the cusp poles by a fixed divisor on the compact modular curve. The resulting space and its zero constant term conditions are defined over \(\K\). This follows from the algebraic modular line bundle and expansions on Tate curves with level structure \cite[\S2, especially Remark~2.5]{Can}. Equivalently, multiply by a power of \(\Delta\), take a Fourier basis of holomorphic modular forms over a number field and impose linear conditions at the cusps. An algebraic basis has expansions in one number field after adjoining roots of unity for the level. This proves the second assertion by solving a consistent finite linear system over \(K\).

For the first, positive Fourier rows alone separate the vectors in this space. Indeed a vector in their common kernel is a finite sum of negative Fourier powers, hence bounded as \(z=iy\) tends to zero. At zero one can also use the expansion after inversion. A pole there would give exponential growth as \(y\to0\), impossible. Without a pole, the vanishing constant gives \(O(y^{-k}\exp(-c/y))\) for some \(c>0\). A finite sum of exponentials analytic at zero cannot decay this fast unless it vanishes identically. Thus finitely many positive rows have full rank. Solving for the basis coordinates proves the claim.
\end{proof}

\subsection{Which cusp form must we add?}
We have matched the poles of \(h\) with a form \(h_0\) over the polar field \(E\). To recover \(h\) we still have to find the cusp form \(h-h_0\). One newform at a time, this is a problem in two coordinates.

Suppose \(h_0\) has coordinates \((\mu,\lambda)\) in a plane where the newform is \((1,0)\). Adding a multiple of the newform changes only the first coordinate. The shadow forces \(h\) onto a line of the form \((\beta t,t)\). The second coordinate fixes \(t=\lambda\), so the unique correction is
\[
         (\mu,\lambda)+(\lambda\beta-\mu)(1,0)
                        =(\lambda\beta,\lambda).
\]
Here \(\mu,\lambda\) lie in \(E\). The slope \(\beta\) is the only possible source of a new number. We now identify the line, then show why every copy of a newform gives the same slope.

\subsection{An exact differential}
We recall the comparison in a form that works for odd weights and all characters. Use the parabolic cohomology
\[
 U=H^1_{\mathrm{par}}(Y_1(N),\operatorname{Sym}^r R^1p_*\Q)
\]
of the universal elliptic curve \(p\). Parabolic means the image from compact supports. Write \(P:U_{\dr,\C}\longrightarrow U_{B,\C}\) for de Rham to Betti comparison. The algebraic description of Kazalicki and Scholl \cite[Theorem~5.1 and Remark~(ii)]{KS}, also \cite[\S\S5--6]{Can}, gives
\[
     U_{\dr}=\ess_k^! /D^{r+1} M_{-r}^!,
     \qquad [h]\longmapsto
      \left[h(z)(X-z)^r\,dz\right]
\]
in the polynomial description on the Betti side, up to a common nonzero comparison scalar. The quotient is taken over the chosen field of definition. Here \(M_{-r}^!\) denotes weakly holomorphic forms. The scalar comes from trivializing the invariant differential and identifying the standard representation with its dual. Neither the scalar nor its complex conjugate will be used as a polynomial coefficient.

The Eichler--Shimura decomposition \cite[Theorem~5.4]{Can} has a holomorphic summand from cusp forms and an antiholomorphic summand from their conjugates. The latter contains \(P[h]\). In weight zero the ordinary differential \(dF=2\pi i h\,dz+(i/2)\overline{g}\,d\bar z\) is exact, so the two terms represent opposite classes. In weight \(-r\), the function \(F\) itself need no longer be invariant. To make the same argument transform correctly we put its first \(r\) derivatives together with \(F\) in the Taylor polynomial
\[
             J(z,X)=\sum_{j=0}^r\frac{\partial_z^jF(z)}{j!}(X-z)^j.
\]
For \(\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\) in the group,
\((cX+d)^rJ(\gamma z,\gamma X)=J(z,X)\).
Both sides are polynomials of degree at most \(r\). The transformation identity for \(F\), expanded in the holomorphic variable with \(\bar z\) fixed, equates their Taylor coefficients through degree \(r\). Thus \(J\) is a smooth section of the polynomial local system on the open curve.

On differentiating in \(z\) all but the top term cancel. In the other variable use \(\partial_{\bar z} F=(i/2)y^r\overline{g(z)}\) and the binomial theorem. The result is
\begin{equation}\label{eq:jet}
 dJ=\frac{(2\pi i)^{r+1}}{r!}h(z)(X-z)^r\,dz
   +\frac{i}{2(2i)^r}\overline{g(z)}(X-\bar z)^r\,d\bar z .
\end{equation}
The sum is exact in ordinary cohomology, into which parabolic cohomology injects. Thus the class of \(h\) corresponds, up to one nonzero scalar, to the antiholomorphic class of \(g\). In particular it vanishes exactly when \(g=0\). This calculation is the comparison behind the mock modular Eichler--Shimura theory of \cite{BGKO,Can}. It avoids any choice of normalization of a Petersson product.

\section{One coordinate for each newform}\label{sec:plane}
For a newform \(f\) write \(f^\#(z)=\overline{f(-\bar z)}\), so \(a_n(f^\#)=\overline{a_n(f)}\). The two lines in the plane labelled by \(f\) come from \(f\) and the complex conjugate of \(f^\#\). Confusing this second line with the complex conjugate of \(f\) would put the shadow in the wrong plane when the character is nonreal.

\subsection{The geometric realizations}
Here are the details of the decomposition we need. At primitive level \(L\), the system of Hecke eigenvalues of \(f\) away from \(L\) cuts out a two-dimensional space \(W_f\) in parabolic cohomology over \(\K\). The top filtered line is generated by \(u_f=[f]\). We use the pullback convention for Hecke correspondences giving their classical action on modular forms \cite[Proposition~4.1.3]{Scholl}. The other line is antiholomorphic by Eichler--Shimura and multiplicity one. These statements use the newform theorem of Atkin--Lehner and Li \cite{Li,DI,Stein} and Scholl's realization \cite[\S4.2.0]{Scholl}.

More explicitly, work first at a fine full level with all components, and take the invariants which retain a point of order \(L\). Rational averaging gives this operation in all realizations. For \(r>0\), Scholl's projector on a smooth projective desingularization of the \(r\)-fold fiber product realizes parabolic cohomology in degree \(r+1\) \cite[Theorems~1.2.1 and 1.2.4]{Scholl}. Use a finer auxiliary level and invariants at small levels. For \(r=0\) use \(H^1(X_1(L))\) directly and the weight-two Eichler--Shimura realization \cite[\S2.1, Remark~2.1.2]{Loe}. These rational systems are compatibly presented in the sense of \cite[\S8.1]{OAI}. The projectors are algebraic correspondences on smooth projective cohomology, respecting the Hodge, de Rham and dyadic realizations. We use the orbit theorem on the rational systems. Hecke eigenplanes are selected by algebraic changes of basis only afterwards.

Let \(C\) be the \emph{linear} map on Betti cohomology induced by conjugating complex points of the curve and the universal family. The correspondences over \(\Q\) commute with \(C\). Hence it preserves each \(W_f\) after extending scalars linearly and exchanges the Hodge lines there. On the upper half-plane the map sends \(z\) to \(-\bar z\). In the polynomial description this carries the holomorphic class of \(f\) to a nonzero multiple of the antiholomorphic class of \(f^\#\). Indeed \(f(-\bar z)=\overline{f^\#(z)}\), and reflection of the polynomial variable gives the antiholomorphic polynomial up to sign. In contrast, conjugating the scalar coefficients of a Betti vector conjugates its Hecke eigenvalues.

At level \(N\) there is a copy \(W_{f,d}\) for each \(Ld\mid N\). The degeneracy map pulls the holomorphic line back to \(f(dz)\). On elliptic curves with a marked point \(R\) of order \(N\), quotient by the subgroup generated by \((N/d)R\), then mark the image of \((N/(dL))R\). The image has order \(L\). The isogeny on the family and pullback on the base give a morphism over \(\Q\). In the uniformization with point \(1/N\) the quotient uses \(z\mapsto dz\) on the base and multiplication by \(d\) on the fiber coordinate. The pullback on the holomorphic line contributes \(d\) from the base differential and \(d^r\) from the fibers. Divide by \(d^{r+1}\) to normalize it. Use the same map on both vectors of a basis. It commutes with comparison and with \(C\). One may perform these maps on fine covers and take invariants. Since the \(f(dz)\) are a basis by \cite[Theorem~9.4]{Stein}, their two lines per copy give a direct sum exhausting \(U_\C\). The model using a point of order \(N\) and the model using a marked copy of \(\mu_N\) in \cite[\S2]{Can} agree after choosing a primitive root of unity. This change preserves algebraicity. Throughout, the Betti involution and the arithmetic action refer to the point model. This supplies algebraic de Rham coordinates even when several copies have the same good-prime eigenvalues.

\newpage
\subsection{The slope of the antiholomorphic line}
Brown \cite[(1.9)]{Brown} exhibits a single period ratio for a level-one eigenform. Candelori \cite[(6.6) and the discussion following it]{Can} relates the coefficient question to the arithmetic of the antiholomorphic line. See also the geometric proof of regularization in \cite[Theorem~4.1]{CC}. For Poincar\'e series, Fonseca \cite[Proposition~10.1 and Theorem~10.2]{Fon} uses one ratio per newform under the assumption in Theorem~10.2 that the entire \(\Gamma_0(N)\) cusp space is new. We keep track of all the old copies and characters on \(\Gamma_1(N)\).

Complete \(u_f\) to a basis \(u_f,v_f\) over \(\K\) in \(W_{f,\dr}\). Define \(\beta_f\) by
\begin{equation}\label{eq:slope}
          P^{-1}CPu_f\ \in\ \C^\times(v_f+\beta_f u_f).
\end{equation}
Here \(v_f\) is an algebraic choice of complement. The vector \(v_f+\beta_f u_f\) spans the antiholomorphic line, which need not be defined over \(\K\). Its \(v_f\)-coordinate can be normalized to one because the Hodge lines are distinct. Changing the second basis vector changes \(\beta_f\) by an invertible affine transformation over \(\K\). In the transported bases \(u_{f,d},v_{f,d}\) all copies have the same slope.

Take \(K=E\) in Lemma~\ref{lem:linear}. By \eqref{eq:der} the polar coefficients of \(h\) generate this same field over \(\K\). Choose \(h_0\) over \(E\) as in the lemma and expand
\[
 [h_0]=\sum_{f,d}(\mu_{f,d}u_{f,d}+\lambda_{f,d}v_{f,d}),
 \qquad \mu_{f,d},\lambda_{f,d}\in E .
\]
The difference \(h-h_0\) is holomorphic and cuspidal, so it can change only the \(u\)-coordinates. Equation~\eqref{eq:jet} puts \([h]\) on the antiholomorphic side. In each plane the \(u\)-coordinate must therefore be \(\lambda_{f,d}\beta_f\). Since cusp forms inject into cohomology, we obtain an equality of forms
\begin{equation}\label{eq:all}
 h=h_0+\sum_{f,d}(\lambda_{f,d}\beta_f-\mu_{f,d})\, f(dz).
\end{equation}
Moreover \(\lambda_{f,d}\ne0\) exactly when \(f^\#(dz)\) occurs in \(g\). This follows from the direct sum and the identification of the antiholomorphic lines. No algebraicity assumption on the coefficients of the shadow has entered.

For a CM newform \(f\), take the good lift for \(f^\#\) supplied by \cite[Theorem~1.1 and Corollary~1.2]{ELS}. Its derivative has algebraic expansion, so gives an algebraic de Rham vector by Lemma~\ref{lem:linear}. This vector spans the indicated antiholomorphic line by \eqref{eq:jet}. Thus \(\beta_f\in\K\). The same reasoning works after pulling up to a fine level.

\section{How many slopes can vary independently?}\label{sec:group}

Take a list \(f_1,\ldots,f_s\) of non-CM newforms of weight \(k\), one from each of several distinct twist classes. We first prove independence without the extra period fields of Section~\ref{sec:lower}.

\begin{lemma}\label{lem:independence}
The slopes \(\beta_{f_1},\ldots,\beta_{f_s}\) are algebraically independent over \(\K(\pi)\), even after adjoining the entries of all the holomorphic columns \(Pu_{f_i}\).
\end{lemma}

\begin{proof}
Include the rational systems at their primitive levels and the Tate line \(\Q(-1)\) in one direct sum. Use \(P\) for the comparison of this sum. OpenAI's theorem \cite[Theorem~7.3]{OAI} says that the connected Zariski closure of the dyadic image in the Betti marking descends to a group \(G\) over \(\Q\), and that
\begin{equation}\label{eq:orbit}
      R(P)=0\quad\Longrightarrow\quad R(bP)=0
      \quad (b\in G(\C),\ R\in\K[X_{ij}]).
\end{equation}
Our \(P\) is their \(c_U^{-1}\). Rational functions are allowed wherever their denominators stay nonzero. We will use elements fixing the Tate line, so the entry \(2\pi i\) there is fixed.

\head{One plane}
Choose a single embedding of \(\K\) into \(\Qq\) for all the coefficient fields. On each chosen plane the connected projective image is \(\PGL_2\). Indeed the open image theorem of Momose and Ribet in the adelic form of Loeffler \cite[Theorems~2.2.2 and 2.3.1]{Loe} gives openness after finite restriction in the group with the cyclotomic norm condition. This includes the place \(2\), where an assertion for almost all primes would be insufficient. See also Ribet \cite[\S3, p.~191]{Rib}. After scalar extension the degree-two central simple algebra splits, and the norm-one group projects onto \(\SL_2\) in our chosen embedding. An open subgroup has the same Lie algebra. The cohomological Frobenius convention agrees with \cite[\S2.1]{Loe}.

\head{Two planes}
If a pair of connected projective images were not the full product, the Lie algebra would be the graph of an isomorphism by simplicity of \(\mathfrak{sl}_2\). Such an isomorphism is inner over \(\Qq\), so after conjugation the connected projective group is diagonal. The two projective representations agree on an open normal subgroup of the absolute Galois group of \(\Q\). They then agree everywhere. Indeed for any Galois element the two images induce the same conjugation on the dense common image of that normal subgroup. Its centralizer in \(\PGL_2\) is trivial.

Consequently the two linear representations differ by a continuous scalar character. Its square is finite since the determinants have the same cyclotomic power, with finite nebentypus factors. The character is finite and hence Dirichlet by Kronecker--Weber. At good primes the traces now give a twist relation in our original complex embeddings. This contradicts the choice of the forms. This argument compares individual embeddings, a distinction from the adelic product criterion up to Galois conjugacy in \cite[Theorem~3.4.1]{Loe}.

\head{All planes}
A Lie subalgebra of \(\mathfrak{sl}_2^s\) projecting onto every pair and each individual factor is the full sum. Induct on \(s\). The kernel of projection away from the last factor is an ideal in that factor. If zero, the subalgebra is the graph of a surjection from the preceding sum to \(\mathfrak{sl}_2\). The summands have commuting ideal images, so precisely one surjects, contradicting the pair calculation. Thus the kernel is the last factor.

Taking commutators in the linear image removes the scalar parts and acts trivially on the Tate line. Its Lie algebra on the selected planes is therefore the full sum of the trace-zero algebras. The planes are defined by algebraic Hecke projectors, so this assertion about the image of the derived Lie algebra is a rank assertion over \(\K\) on the rational group supplied by \eqref{eq:orbit}. It transfers to \(\C\). The image of the connected derived group thus contains the product of the special linear groups, with the Tate line fixed. We require no control of its simultaneous action on the unselected planes.

\head{Reading the slopes}
On one plane write \(w=Pu_f\) and \(P(v_f+\beta_f u_f)=cCw\) with \(c\ne0\). The vectors \(w,Cw\) are independent. The expression for the slope is a rational function of \(P\) over \(\K\) since it is a ratio of two coordinates of \(P^{-1}CPu_f\). Choose the determinant-one motion
\[
                   bw=w,\qquad bCw=Cw+t w .
\]
At \(bP\) the new antiholomorphic direction in the formula for the slope is obtained from
\[
      (bP)^{-1}C(bP)u_f=P^{-1}(Cw-tw)
                        = c^{-1}\big(v_f+(\beta_f-ct)u_f\big).
\]
Here \(C\) is a fixed rational Betti matrix. No entry of the varying comparison is complex conjugated. The denominator of the slope remains nonzero. These motions assign arbitrary complex values to all \(s\) slopes independently. All holomorphic columns \(Pu_{f_i}\) and the Tate entry \(2\pi i\) stay fixed. If a polynomial relation had coefficients rational in these entries, we could clear denominators and apply \eqref{eq:orbit}. With those coefficients fixed, the polynomial would vanish at every point of \(\C^s\). All its coefficients must therefore vanish.
\end{proof}

\section{Why a twist contributes no extra parameter}\label{sec:twist}

\begin{lemma}\label{lem:affine}
If two non-CM primitive forms \(f,f'\) are Dirichlet twists, then
\(\beta_f=A+B\beta_{f'}\) for \(A,B\in\K\) with \(B\ne0\).
\end{lemma}

\begin{proof}
If \(f\) has level \(L\), pull its plane up to \(\Gamma_1(L_0)\) with \(L\mid L_0\) and \(L_0\ge5\), using the copy with \(d=1\). By the quotient in Section~\ref{sec:jet}, represent \(v_f\) there by a period-one form \(H_0\in\ess_k^!\) over \(\K\). The form \(H_0+\beta_f f\) represents a purely antiholomorphic class. We will transport this fact to the twist, including when the conductor changes.

Write \(f'\) as the primitive twist by \(\chi\) of modulus \(m\). For a period-one form define
\[
 \mathcal U_\chi H(z)=\sum_{j\bmod m}b_jH(z+j/m),\qquad
         b_j=m^{-1}\sum_{a\bmod m}\chi(a)\exp(-2\pi i aj/m).
\]
These coefficients are algebraic and the \(n\)-th Fourier mode is multiplied by \(\chi(n)\). Each translation is read on a sufficiently small common congruence subgroup. The upper triangular change of cusp coordinates preserves zero constant terms. On the polynomial-valued differential it is pullback followed by the substitution \(X\mapsto X+j/m\). Thus it takes holomorphic and antiholomorphic cusp classes into their respective summands, and exact differentials to exact ones. We can take the common subgroup of the form \(\Gamma_1(N')\) since conjugating by these translations sends \(\Gamma_1(N')\) into \(\Gamma_1(L_0)\) for \(m^2 L_0\mid N'\), where \(L_0\) is the starting level. Enlarge \(N'\) also to contain the level of \(f'\).

The nonzero cusp form \(\mathcal U_\chi f\) belongs to the oldspace of \(f'\). For clarity, if \(f\) has character \(\epsilon\), then \(\mathcal U_\chi f\) has character \(\epsilon\chi^2\) at this level. For \(\gamma\in\Gamma_0(N')\) with diagonal entries \(a,d\), move the translation by \(j/m\) across \(\gamma\). The new translation index is \(j'\equiv d^2j\bmod m\), since \(aj'\equiv dj\bmod m\). The remaining matrix lies in \(\Gamma_0(L)\) with lower right entry congruent to \(d\bmod L\), and \(b_{j'}=\chi(d)^{-2}b_j\). The prime-index Hecke formula now gives eigenvalue \(\chi(p)a_p(f)\) for \(p\nmid N'\). The first coefficient is \(1\).

To check the primitive label, compare these eigenvalues with those of \(f'\) away from a finite set. Equality of prime traces there also gives equality of the corresponding characters. Indeed the dyadic representations for \(f'\) and the twist of \(f\) have equal trace on a dense set of Frobenius conjugacy classes by Chebotarev, hence everywhere. Their determinants agree by
\(2\det T=(\operatorname{tr}T)^2-\operatorname{tr}(T^2)\).
Removing the common cyclotomic factor gives the asserted equality of characters.

Decompose \(\mathcal U_\chi f\) in the oldform basis at level \(N'\). Every primitive label occurring has the same eigenvalues as \(f'\) away from finitely many primes. By multiplicity one across levels \cite[Remarks~6.3.3--6.3.4]{DI}, each such label is \(f'\). Thus \(\mathcal U_\chi f\) is a sum of copies \(f'(dz)\), even if its coefficients at bad primes differ from those of \(f'\).

Only \(f'(z)\) contributes to the first Fourier coefficient. Its multiplier must therefore be \(1\). Write \(b,c\) for the algebraic coordinates of the class of \(\mathcal U_\chi H_0\) in this plane. Since the twisted sum is still antiholomorphic, its coordinates \((b+\beta_f,c)\) satisfy
\[
                          b+\beta_f=c\beta_{f'} .
\]
If \(c=0\), then \(\beta_f\) would be algebraic, contrary to Lemma~\ref{lem:independence}. This proves the assertion.
\end{proof}

\newpage
\section{The coefficient field and the CM exception}
\begin{proof}[Proof of Theorem~\ref{th:rank}]
Conjugating all eigenforms conjugates the twisting characters, preserving the partition. Choose \(t_j\) to be the slope of one primitive representative of each active non-CM class on the holomorphic side. For every \(f\) in that class write
\(\beta_f=A_f+B_f' t_j\) by Lemma~\ref{lem:affine}, with \(A_f,B_f'\in\K\) and \(B_f'\ne0\). Insert these expressions into \eqref{eq:all}. The coefficient of \(t_j\) is
\[
              B_j(z)=\sum_{\text{\(f\) in class }j}\ \sum_d
                         \lambda_{f,d}B_f' f(dz).
\]
It is nonzero. In fact it has exactly the asserted support since the \(f(dz)\) form a basis. Distinct \(B_j\) use disjoint parts of that basis. All remaining terms, including those from CM slopes, have Fourier coefficients in \(E\). Equations~\eqref{eq:der} and \eqref{eq:all} give \eqref{eq:series} and the inclusion \(\K(a_n:n>0)\subseteq E(t_1,\ldots,t_{s(g)})\).

For the reverse inclusion put \(K=\K(a_n:n>0)\). The positive coefficients of \(h\) belong to \(K\) by \eqref{eq:der}. Thus Lemma~\ref{lem:linear} recovers all its polar coefficients in \(K\), so \(E\subseteq K\). The matrix of positive Fourier coefficients of the \(B_j\) has full column rank. Choose \(s(g)\) independent rows and solve \eqref{eq:series} over \(K\) for the \(t_j\). This proves the field equality. For \(E=\K\), Lemma~\ref{lem:independence} now gives both the transcendence degree and the coefficient test.
\end{proof}

We do not assert independence over arbitrary \(E\). For example, multiply a good lift of \(\Delta\) by its period ratio \(t_1\). It has a nonzero polar term by the Stokes argument below. Now \(E=\K(t_1)\) already contains the parameter of its single active class.

For \(E=\K\) the same argument gives a test for any selected finite list of positive indices. Its coefficients have transcendence degree equal to the rank of the corresponding rows of \((a_n(B_j))\). Indeed independent linear forms in independent variables are algebraically independent, by extending to an invertible linear substitution.

\begin{proof}[Proof of Theorem~\ref{th:classification}]
If the positive coefficients are algebraic, Lemma~\ref{lem:linear} applied to \eqref{eq:der} recovers all polar terms over \(\K\), also at the other cusps. Theorem~\ref{th:rank} forces \(s(g)=0\). Conversely when both conditions hold \eqref{eq:series} has no transcendental terms.

We must still address the constant term which differentiation erased. For every CM basis element \(f(dz)\) in the shadow take the good lift of \(f\) from \cite{ELS} and dilate it by \(d\). Denote the resulting forms by \(F_i\). Their shadows are nonzero scalar multiples of distinct basis elements, and each \(F_i^+\) is algebraic at infinity. Their polar terms are algebraic at every cusp by the same argument with \eqref{eq:der}. Antilinearity of \(\xi\) allows us to write
\[
                         F=H+\sum_i c_i F_i
\]
with \(H\) weakly holomorphic. We claim that all \(c_i\) are algebraic.

For this, a harmonic form \(G\) with no polar terms at any cusp and with cuspidal shadow \(g_G\) must have zero shadow. Indeed \(Gg_G\,dz\) is invariant and
\[
              d(Gg_G\,dz)=-y^r|g_G|^2\,dx\wedge dy .
\]
Truncate the cusps and apply Stokes' theorem. The boundary integrals tend to zero by boundedness in cusp coordinates and exponential decay of the cusp form. This is the vanishing case of the principal part pairing in \cite[\S2.1, p.~138, Stokes display in the published version, (2.6) in arXiv v2]{ELS}.

Bound the poles of \(H\) by those of \(F\) and the lifts together. The weakly holomorphic forms of this weight with that bound have a basis over \(\K\). When \(r=0\), choose a complement to constants by requiring constant term zero at infinity. The columns of polar data for this basis and for the \(F_i\) are independent. Any relation gives a form without polar terms, hence with zero shadow. Independence of the shadows first removes every \(F_i\). The remaining holomorphic form of negative weight vanishes, and in weight zero our complement excludes constants. The polar data of \(F\) therefore recover all \(c_i\) and the weakly holomorphic part modulo constants by linear equations over \(\K\). This proves the assertion on \(a_0\), including the stated freedom in weight zero. The dilation at the start preserves the constant at infinity.
\end{proof}

\begin{corollary}\label{co:family}
For any finite family of these forms with algebraic polar terms, the transcendence degree of their combined positive coefficients over \(\K(\pi)\) is the number of non-CM twist classes occurring in the union of their shadows. Count different weights separately. In particular this applies to the components of a vector-valued form of integral weight at most zero whose representation is trivial on a congruence subgroup.
\end{corollary}
\begin{proof}
Use a common choice of \(v_f\) for each primitive form. By Theorem~\ref{th:rank} and Lemma~\ref{lem:affine}, the combined field over \(\K\) is generated by one slope per class. For several weights the only new issue in Lemma~\ref{lem:independence} is a possible diagonal projective image between two different weights. This would identify the trace-zero endomorphism representations after a finite extension. A weight-\(k\) plane has Hodge--Tate weights \(0,k-1\). Indeed the whole cuspidal summand has only these two weights by filtered comparison \cite[Theorem~3.6]{Bei} and Eichler--Shimura, and the determinant of the plane has weight \(k-1\). We count \(\Q_2(-1)\) with weight one. The trace-zero endomorphisms therefore have weights \(1-k,0,k-1\), which distinguish \(k\) even after finite extension. This rules out the diagonal. The rest of the independence proof is unchanged.
\end{proof}

\section{How often transcendence occurs}\label{sec:density}

The coefficient test becomes particularly simple when the polar terms are algebraic. For instance, if one non-CM class has no cancellation at \(n_0\), the same holds at many \(n_0m\). The point is to choose \(m\) so that every twist acts on it by the same factor.

\subsection{Algebraic polar terms}
Choose a finite set of primes \(S\) containing the primes of the level, all primes dividing a twisting modulus and the exceptional primes in the eigenvalue comparisons. Include also the finitely many primes needed for the character identities below. Choose \(f_j\) in class \(j\) on the holomorphic side of \eqref{eq:all}. Write \(\chi_f\) for the twist giving \(f\). For \(m\) prime to \(S\),
\[
                          a_m(f)=\chi_f(m)a_m(f_j).
\]
Indeed the nebentypus transforms by \(\chi_f^2\), as in the translation calculation above, and the prime power Hecke recurrence gives the formula. Consequently, for \(m\) prime to \(n_0\) and \(S\), with \(m\equiv1\) modulo all twisting moduli, we have
\[
                  a_{n_0m}(B_j)=a_m(f_j)a_{n_0}(B_j).
\]
Every dilation index \(d\) is supported on \(S\), so its divisibility test is unchanged.

If \(a_{n_0}\) is transcendental, choose a class \(j\) with \(a_{n_0}(B_j)\ne0\).
Serre's prime estimate \cite[Theorem~15]{Serre}, also \cite[(1.2)]{KRW}, gives
\[
                  \sum_{p\,:\,a_p(f_j)=0}1/p<\infty .
\]
Take \(m\equiv1\) modulo a common multiple of \(n_0\), the primes in \(S\), the twisting moduli and the desired progression modulus. Require also that \(m\) be squarefree and avoid the zero primes of \(f_j\). These conditions have positive density. A finite sieve gives a positive product of local densities, with a nonzero limiting product since both the displayed sum and \(\sum_p p^{-2}\) converge. The upper density of the omitted exclusions is bounded by the tails of the two sums, by counting multiples. For these \(m\), multiplicativity gives \(a_m(f_j)\ne0\). Thus \(n_0m\) gives positive lower density in the specified progression.

For existence of the density, split \(n=um\) with \(u\) supported on \(S\) and \(m\) prime to \(S\). For fixed \(u\), each \(a_n(B_j)\) is
\[
  a_m(f_j)\sum_{f,d\,:\,d\mid u}
       \lambda_{f,d} B_f' a_{u/d}(f)\chi_f(m)
\]
where the sum is over class \(j\). The sum is periodic in \(m\). To test \(a_m(f_j)\ne0\) one only needs the prime valuations of \(m\), by multiplicativity. At primes \(p>Y\) a failure requires \(p^2\mid m\) or \(p\mid m\) with \(a_p(f_j)=0\), of upper density tending to zero as \(Y\to\infty\). At finitely many primes one can cap the valuations at a cost tending to zero. The finitely many tests, including the original progression, are now periodic. Finally, the upper density lost in cutting off the \(u\)-sum at \(U\) is at most
\(\sum_{u>U,\ p\mid u\Rightarrow p\in S}1/u\), which tends to zero by a finite Euler product. Thus the indicator is approximable in upper density by periodic sets, proving existence of its density.

\subsection{When a polar coefficient is transcendental}
We need one elementary fact about weakly holomorphic forms. A pole forces nonvanishing on at least one progression. We include the argument because the different rational points of fastest growth can cancel on some residue classes.

\begin{lemma}\label{lem:pole}
Let \(H\) be weakly holomorphic of integral weight \(k\ge2\) on a congruence group, of period one, with a pole at some cusp. There is a progression on which all sufficiently large positive Fourier coefficients of \(H\) are nonzero.
\end{lemma}
\begin{proof}
For each reduced rational \(\alpha=a/c\), \(c>0\), choose
\(\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\Z)\).
Write \(m_\alpha\ge0\) for the pole order of \(H|_k\gamma\) in the local coordinate of period \(w_\alpha\), zero if regular. Use a common principal level as period if desired. Put
\[
       A_\alpha=\frac{m_\alpha}{w_\alpha c^2},\qquad
       A=\max_{\alpha\in\Q/\Z} A_\alpha .
\]
There are finitely many slash expansions since the group has finite index. A cusp at infinity also has finite rational representatives by the principal subgroup. Hence \(A>0\) is attained at finitely many points modulo one, and all smaller values are bounded away from \(A\).

For \(z=\alpha+t+iy\) with \(|t|\le y\) at a maximizing point, use
\(\gamma^{-1}z=-d/c-1/(c^2(t+iy))\). Its height tends uniformly to infinity. The leading Fourier term gives
\[
 H(z)=C_\alpha(t+iy)^{-k}
       \exp\!\left(\frac{2\pi i A}{t+iy}\right)
           (1+O(\exp(-\delta/y)))
\]
for \(C_\alpha\ne0\) and some \(\delta>0\).
Off these arcs reduce \(z\) to the standard fundamental domain, writing \(z=\gamma z'\) with \(v=\operatorname{Im}z'\ge\sqrt3/2\). For \(y\) small the lower left entry is nonzero, and we may choose \(c>0\). Now
\[
 v=\frac{y}{c^2((\operatorname{Re}z-a/c)^2+y^2)},\qquad
 |H(z)|\ll(v/y)^{k/2}\exp(2\pi m_\alpha v/w_\alpha).
\]
If the center maximizes \(A_\alpha\) we are more than \(y\) away. Otherwise there is the fixed gap from \(A\). Thus off the arcs the bound is \(O(y^{-k}\exp(2\pi(A-\eta)/y))\) with \(\eta>0\).

To extract the \(n\)-th coefficient, integrate \(H(z)\exp(-2\pi inz)\) over a period. At the center of a maximizing arc the exponential factor has size \(\exp(2\pi(A/y+ny))\), smallest at \(y=\sqrt{A/n}\). Use this height. Moving a distance \(t\) from the center decreases the exponent by \(2\pi A t^2/(y(t^2+y^2))\). On the arc this is comparable to \(t^2/y^3\), so put \(t=y^{3/2}u\). The linear imaginary term cancels since \(n=A/y^2\). After removal of the factor \(\exp(4\pi A/y)\), the exponential has limiting Gaussian \(\exp(-2\pi A u^2)\) and absolute value
\(\exp(-2\pi A u^2/(1+yu^2))\le\exp(-\pi A u^2)\)
for \(|t|\le y\). Dominated convergence gives
\[
 a_n(H)= y^{3/2-k}\exp(4\pi A/y)
     \left(\frac{i^{-k}}{\sqrt{2A}}
     \sum_{A_\alpha=A} C_\alpha \exp(-2\pi in\alpha)+o(1)\right).
\]
The sum is periodic and cannot vanish identically by independence of the distinct finite Fourier characters. This proves the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:density}]
First treat all positive indices at once. When a polar coefficient is transcendental, \eqref{eq:der} gives a transcendental polar coefficient of \(h\). Expand \(h\) in a finite algebraic Fourier basis with the required cusp pole bounds. Choose a \(\K\)-linear functional on the span of the coordinates and \(1\) killing \(1\) and nonzero on that polar coefficient. Apply it to the coordinates of \(h\) to obtain a form \(H\) with a pole. Its coefficients at every cusp result from applying the same functional since every basis expansion is algebraic. Wherever \(a_n(H)\ne0\), the original \(a_n\) is transcendental. Lemma~\ref{lem:pole} gives positive lower density.

For a residue \(a\bmod m\) in the original period \(w\), apply the full-index result to
\[
   \frac1m\sum_{j\bmod m}\exp(-2\pi i aj/m)\,F(z+wj/m).
\]
Rational translations preserve harmonicity, cuspidality of the shadow and the cusp growth condition on a common congruence subgroup. The positive terms are exactly those selected, with zeros inserted elsewhere. A further integral dilation only inserts more zeros, changing the density by a fixed factor. Thus one transcendental term implies positive lower relative density in the progression. With algebraic polar terms the earlier argument already gives the limit.
\end{proof}

\newpage
\section{Denominators}
The lower bound comes from integrating \(h\) just once. Each further integration multiplies the \(n\)-th coefficient by \(w/n\). If an integer clears the resulting coefficients, multiplying that integer by \(w\) clears the preceding ones. For the upper bound we count the factors introduced by all \(r+1\) integrations.
\begin{proof}[Proof of Theorem~\ref{th:den}]
Use the original period \(w\). By Lemma~\ref{lem:linear} and \eqref{eq:der}, \(h\) has a Fourier expansion in one number field. All nonconstant coefficients of \(F^+\) belong to that field as well. The full Eichler class of \(h\) is nonzero by \eqref{eq:jet} and \(g\ne0\). The polynomial model used there identifies with the symmetric power in \cite{WYZ} by the invariant determinant pairing of the standard representation. Restriction to a principal subgroup allows trivial character.

Wang, Yi and Zhang \cite[Theorem~1.1]{WYZ} give positive lower exponential growth of the common denominators of the \emph{first} primitive
\[
                    Jh=\sum_{n\ne0}(n/w)^r a_n\exp(2\pi inz/w).
\]
Their denominator includes the finitely many negative indices. If \(B\) clears those of \(Jh\), then \(Bw^r A_X\) clears all its indices through \(X\), proving the lower bound. By \cite[Lemma~2.1]{WYZ}, some fixed integer \(L\) clears the coefficients of \(h\). Thus
\(L\operatorname{lcm}(1,\ldots,\lfloor X\rfloor)^{r+1}\)
clears the positive indices of \(F^+\) through \(X\). The logarithm is \(O(X)\) by Chebyshev's estimate. Each individual \(a_n\) has denominator dividing \(Ln^{r+1}\).
\end{proof}

\subsection*{Proof of Corollary~\ref{co:residue}}
Each rational translate in the residue projection in Section~\ref{sec:density} has algebraic polar data by Section~\ref{sec:jet}. Applying \(\xi_{-r}\) conjugates its scalar multiplier, so the projection has shadow \(g_{-a,m}\). Theorems~\ref{th:classification}, \ref{th:density} and \ref{th:den} give the two nonzero cases. If the projected shadow vanishes the projection is weakly holomorphic. Its polar terms are algebraic. In weight zero subtract its constant at infinity, which changes no positive coefficient. The algebraic Fourier basis argument in the proof of Theorem~\ref{th:classification} places this weakly holomorphic expansion in a number field. Now \cite[Lemma~2.1]{WYZ} gives a common denominator.\hfill\(\square\)

\newpage
\section{Independence over periods of lower dimension}\label{sec:lower}

Here we ask how large a variety is needed to obtain a transcendental coefficient by field operations on its periods. Only this section uses the comparison results of our companion paper \cite[\S\S3, 5]{Dim}.

For \(d\ge1\) let \(P_d\) be the algebraic closure in \(\C\) of the field generated by periods of varieties of dimension at most \(d\), with the relative cohomology convention of \cite{Dim}. Write \(\FF_d\) for its algebraic closure after adjoining all finite iterated integrals of regular algebraic one-forms along paths on smooth affine curves over \(\K\) between ordinary algebraic endpoints.

\begin{corollary}\label{co:lower}
Suppose \(r=k-2\ge1\) and the polar terms are algebraic. Each positive coefficient belongs to \(P_{r+1}\). The slopes in Theorem~\ref{th:rank} remain algebraically independent over \(\FF_r\). In particular each transcendental positive coefficient is transcendental even over \(\FF_r\).
\end{corollary}
\begin{proof}
By Scholl's construction the entries of the newform comparisons lie in \(P_{r+1}\). Their inverses and the rational functions giving the slopes are in this field, proving the upper bound by \eqref{eq:series}.

We spell out why the dimension argument in \cite[\S5]{Dim} works for the chosen coefficient embeddings, which may be planes in much larger rational systems. Include finitely many lower period matrices \(W=\bigoplus W_j\) and path matrices \(A\) in the orbit problem. We use three inputs from that paper. Each \(W_j\) has dyadic Hodge--Tate weights in \([0,r]\), with weight one for \(\Q_2(-1)\). Any required finite list of path integrals can be supplied by the \(A\). After adding the relevant curve cohomology to \(W\), the kernel fixing \(W\) acts unipotently on \(A\). These statements use the relative comparison and path filtration there. On a newform plane \(V_i\) the weights are \(0,r+1\) as in Corollary~\ref{co:family}. The filtered comparison applies also at primes of bad reduction.

Work over \(\Qq\) in the Lie algebra \(\mathfrak g\) of the new joint connected group. The projection to the sum of the projective Lie algebras is still onto by Lemma~\ref{lem:independence}. Let \(\mathfrak n\) be the kernel on \(W\). Its projective image is an ideal. If that ideal missed a factor \(i\), there would be an arithmetic quotient
\[
           \bigoplus_j\operatorname{End}W_j
              \ \supseteq\ \mathfrak g/\mathfrak n
              \ \twoheadrightarrow\ \operatorname{End}^0 V_i .
\]
The maps respect the action by conjugation of the Galois group after a finite extension. This is impossible since every weight on the left lies in \([-r,r]\) and the trace-zero target has weight \(r+1\) among its weights. Imposing trivial action also on \(A\) removes only a solvable quotient of \(\mathfrak n\). A sum of simple projective Lie algebras has no nonzero solvable quotient. Hence the simultaneous kernel still projects onto the entire projective sum.

As before its commutators supply all the selected special linear motions, by base change using the algebraic projectors. In a relation with coefficients rational in the lower periods, clear denominators before applying \eqref{eq:orbit}. The motions fix all those coefficients, so the slope calculation is unchanged. Only finitely many auxiliary periods enter any one relation. Algebraic extension of the coefficient field preserves algebraic independence, giving the claim over \(\FF_r\).
\end{proof}

\newpage
\subsection{Recovering the period matrix of Ramanujan's form}\label{sec:delta}
The eleven critical values of \(L(\Delta,s)\) give one column of the period matrix. We show that the first positive coefficient in our opening example recovers the other column.

Put \(K=\K(\pi)\). Write \(P_\Delta=(w,p)\) for the de Rham to Betti comparison of the two-dimensional space attached to \(\Delta\), in the ordered basis \(u_\Delta=[\Delta],v_\Delta\) of Section~\ref{sec:plane} and a rational Betti basis. Write \(K(P_\Delta)\) for the field generated by its four entries over \(K\).

\begin{corollary}\label{co:delta}
For the first positive coefficient \(a_1\) of any good lift of \(\Delta\),
\[
      K(P_\Delta)=K\big(L(\Delta,10),L(\Delta,11),a_1\big).
\]
The three displayed generators are algebraically independent over \(\FF_{10}\). Both conclusions hold with \(a_1\) replaced by any \(a_n\) for which \(n\ge1\) and \(\tau(n)\ne0\).
\end{corollary}

\begin{proof}
In a rational Betti basis of opposite parities for \(C\), the two entries of \(w=P_\Delta u_\Delta\) are nonzero algebraic multiples of \(L(\Delta,11)\) and \(\pi L(\Delta,10)\), respectively. Indeed Brown's period polynomial \cite[(6.1)--(6.3), \S6.3]{BrownMMV} gives the two components from its \(y^{10}\) and \(y^9\) terms after the comparison factor \((2\pi i)^{11}\) is restored, as detailed in \cite[\S7.1]{Dim}. Thus
\[
            K(w)=K\big(L(\Delta,10),L(\Delta,11)\big).
\]
This field contains all eleven critical values. The two chosen values are algebraically independent over \(\FF_{10}\) by \cite[\S7.1]{Dim}.

The level-one form \(\Delta\) has no CM \cite[\S2.2]{Loe}. Equation~\eqref{eq:all} on its single active plane expresses \(a_1\) as an algebraic constant plus a nonzero algebraic multiple of \(\beta_\Delta\), since \(a_1(\Delta)=1\). If we first dilate by \(M\), we read the coefficient at index \(M\) and divide by \(M^{11}\). Hence \(K(a_1)=K(\beta_\Delta)\).

By \eqref{eq:slope} we have \(p+\beta_\Delta w=cCw\) for some nonzero \(c\). Taking the determinant with first column \(w\) eliminates the slope and determines \(c\). We recover the missing column as
\[
              p=\frac{\det P_\Delta}{\det(w,Cw)}\,Cw-\beta_\Delta w .
\]
The denominator is nonzero because the two Hodge lines are distinct. Brown and Hain \cite[Definition~1.5 and Theorem~1.7]{BH} give
\(\det P_\Delta\in(2\pi i)^{11}\K^\times\), allowing our change of algebraic basis and column order. Thus \(p\) belongs to \(K(w,a_1)^2\). Conversely \(\beta_\Delta\) is a rational function of the entries of \(P_\Delta\) by \eqref{eq:slope}, which proves the field equality.

The motions in Corollary~\ref{co:lower} fix the holomorphic column \(w\) as well as the lower periods. Thus \(\beta_\Delta\), and hence \(a_1\), is transcendental over \(\FF_{10}(w)\). Together with independence of the two critical values, this proves the asserted independence of all three generators. The opening formula gives \(K(a_n)=K(a_1)\) whenever \(\tau(n)\ne0\).
\end{proof}

\subsection*{Verification}
{\small\noindent
From the \href{https://github.com/twinheterodox/number-fields-and-arithmetic-geometry/tree/main/mock-modular-classification}{paper directory}, run \texttt{python3 checks/verify.py} with SymPy to check the Taylor identities through degree 18, the shear and column recovery, the character projections and the \(\Delta\) example through index 480.
On December 13, 2026, an independent AI reviewer checked the mathematics and exposition of the 15-page draft and found no gap assuming the cited theorems. Corollary~\ref{co:delta} was added after that audit.\par}

\end{document}